\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=29mm,top=25mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{microtype,needspace,xcolor}
\definecolor{linkblue}{RGB}{23,73,112}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Normal-Closure Growth of Superattracting Algebraic Correspondences},pdfauthor={Etsuo Kato}}
\title{\LARGE\bfseries Normal-Closure Growth of Superattracting\\[3pt] Algebraic Correspondences}
\author{Etsuo Kato}
\date{2 January 2027}
\newcounter{statement}[section]
\renewcommand{\thestatement}{\thesection.\arabic{statement}}
\begin{document}
\maketitle
\begin{abstract}

For a squarefree complex polynomial $P$ of degree $d\ge2$ with $P(0)=0$, we study the path tree of $P(y)=cx^p$, $p\ge2$. For all sufficiently large $|c|$ its geometric groups are full iterated wreath powers of the monodromy group $H$ of $P$. For real algebraic coefficients with $P'(0)>0$ and large positive real algebraic $c$, the branch fixing zero has normal-closure growth rate $\eta=\log|H|$. For every local order $p\ge2$ and ordinary degree $d\ge2$, we realize both zero and maximal growth. For $P(Y)=1-(1-Y)^d$ every nonzero parameter gives full groups if $p\ge d$. When $p=2$ and $d\ge4$ is even, the parameter $c=-\cot^2(\pi/d)$ gives $\eta\le(1-1/d)\log d$. We prove equality for every power of two $d\ge4$ by determining all relations among the radicals at each level.



\end{abstract}

\section{The growth problem}

A single analytic branch selects one path through a tower of algebraic equations. How fast does the field generated by \emph{all conjugates} of that path grow when the degree of each step is fixed? We study this question from \cite[Section~8]{KatoRadicals} with the local order fixed as well.

Let $\mathbb A=\mathbb R\cap\overline{\mathbb Q}$. For a nonconstant real analytic germ $T$ fixing zero, the local order is its vanishing order at zero. Write $X_j=T^{\circ j}(x)$ and $K_j=\mathbb A(X_0,\ldots,X_j)$ in the field of meromorphic germs. The ordinary degree at step $j$ is $[K_{j+1}:K_j]$, equal here to a constant $d\ge2$ from the start. These are fields of functions. We use numerical orbits $x_j=X_j(x_0)$ only for the realization problem. Define
\begin{equation}\label{eq:growth}
L_n=\operatorname{Nor}_{K_0}(K_n),\qquad
a_n=[L_{n+1}:L_n],\qquad
\eta=\lim_{n\to\infty}d^{-n}\log a_n,\qquad \delta=\frac{\eta}{\log(d!)}.
\end{equation}
We call $\eta$ the growth rate and $\delta$ the normalized rate. The limits for $\log a_n$ and for prime valuations with the same scaling exist by \cite[Proposition~7.1]{KatoRadicals}. In the level metric of \cite[Proposition~7.3 and the following remark]{KatoRadicals}, the Hausdorff and lower box dimensions are both $\delta$, and the upper box dimension is $d\delta$. The binary examples of \cite[Section~7]{KatoRadicals} attain $\delta=0,1/2,1$ at order two.

For the preimage tree of a single map, see Odoni \cite{Odoni}, Jones \cite{Jones} and Pink \cite{PinkPolynomial,PinkMorphisms}. Juul, Kurlberg, Madhu and Tucker \cite[preprint Theorem~3.1 and Remark~3.5]{JKMT} obtain full wreath powers for rational maps under critical-orbit separation and generation by inertia. Our kernel argument uses this principle. Their separation hypothesis requires the first image of each selected critical point to differ from that of every other critical point. Formally setting $p=1$ in our equation gives the preimage tree of $P/c$. For $p\ge2$ a backward step also has multiple choices. We control ramification over both ends of a path, allowing several critical points above one critical value. Ingram studies critical dynamics of variable-separated correspondences \cite{IngramCritical} and arithmetic Galois actions on iterated preimages \cite{IngramUniformization}. Here we follow the forward choices of $y$ over a variable $x$ and compute the full geometric group at each depth. Separation at the initial coordinate isolates inertia at one vertex, while separation at the terminal coordinate preserves the local group after adjoining the path.

For cyclic covers, Section~\ref{sec:cyclic} proves fullness for every nonzero parameter when $p\ge d$ by separating characters on the subtrees below the root. This argument allows overlapping branch sets. When $p<d$, explicit relations among siblings can reduce the normal-closure growth even though each step of a single path still has degree $d$. For the exceptional parameters of Theorem~\ref{st:exact} we determine all such relations by separating the roots of successive norms at an odd prime and analyzing the action of a finite $2$-group on the relation module.

\subsection{Realizations}

Following \cite[Section~1]{KatoRadicals}, a realization of a convergent nonterminating orbit with algebraic tail consists of a real algebraic initial vector $s_0$, a fixed update $s_{j+1}=R(s_j)$ and a fixed observation $h$ with $h(s_j)=x_j$ eventually. Both maps must be defined along the orbit. The minimum semialgebraic dimension is the least number of real coordinates when both maps are semialgebraic over $\mathbb A$. For these orbits it equals $\operatorname{trdeg}_{\mathbb A}\bigcup_j K_j$ by \cite[Theorem~2.1]{KatoDimension}. We will also verify minimality directly.

A real radical realization uses fixed finite formulas with algebraic constants, field operations, odd real roots and nonnegative even roots of nonnegative numbers. Complex radical realizations allow complex arithmetic on pairs of real coordinates, principal roots, algebraic rotations, conjugation and extraction of real and imaginary parts as in \cite[Section~1]{KatoRadicals}.

\section{The construction}

Let $P\in\mathbb C[Y]$ be squarefree of degree $d\ge2$ with $P(0)=0$. Its set $V$ of finite critical values omits zero. Write $H\le S_d$ for the Galois group of $P(Y)-z$ over $\mathbb C(z)$ acting on its roots. Fix an integer $p\ge2$ and $c\in\mathbb C^\times$. The small branch is specified by
\begin{equation}\label{eq:branch}
P(T(x))=cx^p,\qquad T(0)=0.
\end{equation}
The inverse function theorem gives $T(x)=(c/P'(0))x^p+O(x^{2p})$.

Let $M_n$ be the field over $\mathbb C(x)$ generated by the coordinates of every labeled path of length at most $n$. At each vertex $u$ the children solve $P(y)=cu^p$. The tree records paths, including all intermediate vertices. Put $W_0=1$ and let $W_{n+1}=H^{d^n}\rtimes W_n$ in the usual rooted action.

Call $\epsilon>0$ \emph{admissible} if $P$ is injective on $D=\lbrace y:|y|<\epsilon\rbrace$, has no zero in $\overline D$ except zero, and satisfies $P(\overline D)\cap V=\varnothing$. Such radii exist by the inverse function theorem and $0\notin V$. For a fixed admissible radius consider the bound
\begin{equation}\label{eq:bound}
|c|\epsilon^p>\max\left\lbrace\max_{v\in V}|v|,\ \max_{u\in\overline D}|P(u)|\right\rbrace.
\end{equation}
\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:main}\textbf{Theorem~\thestatement{}.} (i) If~\eqref{eq:bound} holds for some admissible radius, then for every $n\ge0$ the geometric path group $\operatorname{Gal}(M_n/\mathbb C(x))$ equals $W_n$ in its tree action. The field generated by each path of length $n$ has degree $d^n$ over $\mathbb C(x)$.

(ii) Assume in addition $P\in\mathbb A[Y]$, $P'(0)>0$ and $c\in\mathbb A$ positive. The branch~\eqref{eq:branch} has order $p$, ordinary degree $d$ at each step and
\begin{equation}\label{eq:limits}
\eta=\log |H|,\qquad \lim_{n\to\infty} d^{-n}v_\ell(a_n)=v_\ell(|H|)
\end{equation}
for every prime $\ell$. Every sufficiently small positive rational initial value gives a positive algebraic orbit converging strictly down to zero with minimum semialgebraic dimension one.

Once an admissible radius is chosen, the threshold in~\eqref{eq:bound} depends only on $P,p,\epsilon$ and works at every depth.

\section{Two separation lemmas}

Fix an admissible radius satisfying~\eqref{eq:bound}. If $y\in\overline D$ and $cx^p=P(y)$, then $|x|^p=|P(y)|/|c|<\epsilon^p$. Similarly $cx^p\in V$ implies $x\in D$.

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:initial}\textbf{Lemma~\thestatement{} (separation at the initial coordinate).} Put $B_0=\lbrace x:cx^p\in V\rbrace$ and
\[
B_{j+1}=\lbrace x:cx^p=P(y)\text{ for some }y\in B_j\rbrace.
\]
These sets lie in $D\setminus\lbrace 0\rbrace$ and are pairwise disjoint. For $b\in B_n$ exactly one numerical path of length $n$ starting at $x=b$ ends in $B_0$. Each child equation along it is unramified and each step has nonzero derivative.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} The radius bound and the simple isolated zero give the first assertion by induction. Every path reaching $B_0$ stays inside $D$ by backward substitution. From any point there is at most one child inside $D$ by injectivity. A point of $B_0$ has no child in $D$ by the choice of $P(\overline D)$. Hence two distinct arrival times are impossible, and the path is unique. A step $u\mapsto y$ on it has derivative $cpu^{p-1}/P'(y)$, finite and nonzero since all vertices are nonzero and $P$ is univalent there. Earlier vertices cannot belong to $B_0$.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:terminal}\textbf{Lemma~\thestatement{} (separation at the terminal coordinate).} For a chosen path $x=u_0,\ldots,u_n=u$, the entire path field $F_n=\mathbb C(u_0,\ldots,u_n)$ is unramified over $\mathbb C(u)$ at all points of $B_0$ in the $u$-line. The splitting field of $P(Y)-cu^p$ over $F_n$ has group $H$.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} Read a path backwards. At $u=b\in B_0$ every inverse step takes a $p$th root of $P(u)/c$. At all places above $b$ this quantity is finite and nonzero, since the new point stays in $D\setminus\lbrace 0\rbrace$. The local roots are distinct analytic functions. This proves unramifiedness, also for the normal closure $\widetilde F_n$ of $F_n/\mathbb C(u)$ since all conjugate paths have the same property.

Let $\Omega$ be the splitting field of $P(Y)-z$ over $\mathbb C(z)$, and set $z=cu^p$. The power cover branches only at zero and infinity, and $\Omega$ is unramified at zero. Thus $\Omega\cap\mathbb C(u)$ is unramified at all finite points of the $z$-line. A finite connected cover with this property is trivial by simple connectivity of the complex plane. Since $\Omega/\mathbb C(z)$ is Galois, the two fields are linearly disjoint over $\mathbb C(z)$. Hence $\Omega_u=\Omega\mathbb C(u)$ has group $H$ over $\mathbb C(u)$.

Now $\widetilde F_n\cap\Omega_u$ is unramified above $B_0$ because it lies in $\widetilde F_n$, and at every other finite point because it lies in $\Omega_u$. Thus $\widetilde F_n\cap\Omega_u=\mathbb C(u)$. Again the Galois property gives linear disjointness, so adjoining $F_n$ preserves the group $H$.\nobreak\hfill$\square$

\Needspace{8\baselineskip}
\section{Full kernels}\label{sec:kernels}

\noindent \textbf{Proof of Theorem~\ref{st:main}.} All vertex functions are nonconstant and integral over $\mathbb C[x]$ by the polynomial equations. The fields $M_n$ are finite Galois since embeddings permute paths. Possible finite branch points at level $n$ lie in $B_0\cup\cdots\cup B_{n-1}$ by the discriminant criterion applied successively. The group acts faithfully on the path tree. The kernel of restriction from depth $n+1$ to depth $n$ embeds in a product of $d^n$ copies of $H$ by restriction to the children at each vertex.

Suppose inductively that the action through depth $n$ is $W_n$. In particular it is transitive on depth-$n$ paths. For each finite critical value $v\in V$, choose one $b_0$ with $cb_0^p=v$ and take $n$ backward steps to obtain $b\in B_n$. The field $M_n$ is unramified there. Hence inertia above $b$ in $M_{n+1}$ lies in $\operatorname{Gal}(M_{n+1}/M_n)$. Fix a place above $b$. Since $b$ avoids every earlier $B_j$, the $d$ children of each vertex through depth $n-1$ specialize to distinct values within that family. Thus depth-$n$ vertices correspond bijectively to numerical paths, even if some endpoints coincide. By Lemma~\ref{st:initial} exactly one vertex specializes into $B_0$, necessarily to $b_0$. All other child equations are unramified. For the chosen vertex, the map from the initial coordinate to $cu_n^p$ has nonzero derivative. Thus a small loop at $b$ acts on its children by an inertia generator of the original cover at $v$, and fixes all other children. This statement includes the case of several critical points over one value. The loop gives the full local permutation, possibly a product of cycles.

Transport each such element to one fixed vertex by transitivity. To see that the inertia classes are identified inside $H$, choose once a splitting field of $P(Y)-z$ and identify its roots with the children at the fixed vertex by the substitution $z=cu_n^p$. Any transport fixing the complex constants respects this substitution between vertices. Two identifications differ by an element of $H$. Hence the transported loops belong to the corresponding inertia classes, up to choice of generator.

The stabilizer of the fixed path acts on its children as all of $H$ by Lemma~\ref{st:terminal} and extension of automorphisms to the normal field $M_{n+1}$. Conjugation by this stabilizer preserves support on the fixed vertex. The image on its children of the kernel subgroup supported there is therefore normal in $H$. Conjugating the supported permutations by the stabilizer gives the normal closures in $H$ of the inertia groups at every finite critical value. Together these normal closures generate $H$: their common fixed field in $\Omega$ is unramified at every finite point and hence equals $\mathbb C(z)$. Thus the kernel contains a full copy of $H$ supported at a single vertex, and by transitivity contains all copies independently.

For clarity about the full action, label the children of each vertex using the same abstract splitting field over $\mathbb C(z)$ and a chosen identification as above. Every transition between two such labelings induced by a tree automorphism from the Galois group is an element of $H$. This gives the wreath upper bound. Full kernels and surjectivity onto the preceding levels give equality, starting at $n=0$.

Transitivity makes the path degree $d^n$ and identifies $M_n$ with the geometric normal closure. For part (ii), the arithmetic path degree is at most $d^n$ and cannot be smaller. Thus each ordinary degree is $d$, and extending constants in $L_n$ gives $M_n$ since every path is a conjugate and all path coordinates generate the normal closure. Passing from $\mathbb A$ to $\overline{\mathbb Q}=\mathbb A(i)$ changes each cumulative degree by a factor of at most two. Extending algebraically closed constants further to $\mathbb C$ preserves the geometric degree, since a function field over algebraically closed constants is regular. Consequently
\begin{equation}\label{eq:degree}
[L_n:K_0]=e_n |H|^{(d^n-1)/(d-1)},\qquad e_n=[L_n\cap\mathbb A(i):\mathbb A]\in\lbrace1,2\rbrace.
\end{equation}
Hence $a_n=(e_{n+1}/e_n)|H|^{d^n}$. The factor $e_{n+1}/e_n$ has bounded logarithm and bounded valuation even at $\ell=2$, proving~\eqref{eq:limits}.

Finally, the expansion at zero gives $0<T(x)<x/2$ for small positive $x$, and~\eqref{eq:branch} preserves algebraicity. The roots of $P$ are simple, so for small real $x$ the position of $T(x)$ in the increasing list of distinct real roots of $P(Y)-cx^p$ is constant. Selecting the root of that rank is semialgebraic over $\mathbb A$ by quantifier elimination (use zero if the rank is absent). This gives a scalar update with identity observation. A zero-dimensional state space gives constant output, incompatible with strict decrease on the tail.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:exceptional}\textbf{Remark~\thestatement{} (a sufficient test at finite depth).} For fixed $P,p$, part (i) holds simultaneously at every depth outside an at most countable subset of $\mathbb C^\times$. To see this, fix $N$ and form all backward chains from $cb_0^p=v\in V$ by $cb_{j+1}^p=P(b_j)$ through $j+1=N$. Require every entry to be nonzero, every $P(b_j)$ to be nonzero, and $b_j\ne b'_k$ for any two distinct prefixes $(b_0,\ldots,b_j)$ and $(b'_0,\ldots,b'_k)$, including those of different lengths. These tests hold under~\eqref{eq:bound} by Lemma~\ref{st:initial} and injectivity on $D$. Failure is constructible in $c$: it is the projection of finitely many polynomial equalities and inequalities in one or two such chains, by Chevalley's theorem. By~\eqref{eq:bound} the failure set is disjoint from $\lbrace c:|c|>R\rbrace$ for a single $R$ independent of $N$. It is therefore finite, since every infinite constructible subset of the complex line is cofinite.

For parameters passing the tests, backward steps are unramified above $B_0$. An entry $b_j$ with $j<N$ and $P'(b_j)=0$ would give $cb_{j+1}^p\in V$, contradicting distinctness from length zero. Thus the paths needed for kernels through depth $N$ have nonzero derivatives and unique arrival, as in Lemma~\ref{st:initial}. The preceding proof applies through that depth. Taking the union of the finite exceptional sets proves the claim. Bound~\eqref{eq:bound} additionally guarantees a common range of admissible algebraic parameters. These tests give sufficient conditions. In degree two the set of parameters for which fullness fails is empty by Corollary~\ref{st:quadratic}, although the tests can fail as in Example~\ref{st:overlap}. In contrast, Proposition~\ref{st:collision} gives genuine exceptions, including $(d,p,c)=(4,2,-1)$ for the cyclic family.

\section{Rates at a fixed order and degree}

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:rates}\textbf{Corollary~\thestatement{}.} For every $p,d\ge2$ the values
\[
0,\qquad \frac{\log d}{\log(d!)},\qquad 1
\]
of $\delta$ occur at order $p$, ordinary degree $d$, and minimum semialgebraic dimension one. The middle value is strictly intermediate for $d>2$.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} For zero growth let $t^+=t^p$ and $x=(1-t/2)^{1/d}-1$ with $0<t_0<1$ rational. This extends the binary construction of \cite[Section~7]{KatoRadicals} with a change of scaling and sign. The inverse $t=2(1-(1+x)^d)$ is analytic with nonzero derivative at zero, so the conjugate update has order $p$. The orbit approaches zero from below. It is algebraic and has a scalar semialgebraic update.

Put $R_j=1-t^{p^j}/2$. Then $(1+X_j)^d=R_j$, and the simple zeros of $R_j$ have radius $2^{1/p^j}$. At a zero of $R_j$ for $j\ge1$, all preceding radical extensions, including $\mathbb C(x)/\mathbb C(t)$, are unramified. Thus $R_j$ still has valuation one there and $Y^d-R_j$ is Eisenstein. Every step has degree $d$ over complex constants and hence also over $\mathbb A$. Over $\mathbb C(x)$ the first $n$ new radicals already split their equations. The group embeds by independent multipliers in $(\mathbb Z/d\mathbb Z)^n$ and has order $d^n$, so equality holds. The bounded constant factor as in~\eqref{eq:degree} gives $\eta=0$. In fact for $d\ge3$, the field $L_1$ contains a nonreal primitive $d$th root of unity, giving $a_0=2d$ and $a_n=d$ for $n\ge1$.

For cyclic growth take $P(Y)=1-(1-Y)^d$. Its only finite critical value is one and the splitting action over complex constants is cyclic regular of order $d$. For $d=p=2$ and $c=5$ this is exactly \cite[Proposition~7.2]{KatoRadicals} (one may take $\epsilon=0.6$ in~\eqref{eq:bound}). For maximal growth use $P(Y)=Y-Y^d$. Its critical points are simple and their values distinct, so the transpositions at finite branch points generate a transitive group and hence $S_d$. Both polynomials satisfy the hypotheses of Theorem~\ref{st:main} for every sufficiently large positive $c\in\mathbb A$. All three scalar systems have a one-coordinate semialgebraic realization and a nonconstant tail.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:radicals}\textbf{Corollary~\thestatement{}.} For every $d\ge2$ the cyclic example admits a real radical realization, using only real square roots when $d=2^a$. For $d\ge5$ the symmetric example admits no complex radical realization.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} The cyclic small branch is $1-(1-cx^p)^{1/d}$. In the symmetric case the geometric kernels contain $S_d$, and embed in the arithmetic kernels by restriction after extension of constants. Thus no arithmetic kernel is solvable for $d\ge5$. Apply \cite[Theorem~4.1]{KatoRadicals}.\nobreak\hfill$\square$

For example, at $p=2,d=3$ the positive rates are $\log 3$ and $\log 6$. Their 2-adic normalized limits are respectively zero and one. Thus equal path degrees do not determine the prime-wise growth, even at $\ell=2$.

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:dihedral}\textbf{Example~\thestatement{} (a shared critical value).} Take
\[
P(Y)=\frac94-\left((Y-1)^2+\frac12\right)^2.
\]
Here $P(0)=0$ and $P'(0)=6$. The simple critical point $1$ has value $2$, while $1\pm i/\sqrt2$ are simple critical points with common value $9/4$. In particular $P$ is squarefree. The quadratic composition preserves a partition into two pairs, so $H$ lies in the order-eight group $C_2\wr C_2$. Inertia at $2$ gives a transposition within one pair. Transitivity supplies an element interchanging the pairs, hence also the transposition within the other pair by conjugation. These generate the full group, dihedral of order eight. Inertia at $9/4$ acts by two disjoint transpositions. Theorem~\ref{st:main} gives $\delta=\log 8/\log 24$ at every order $p\ge2$, strictly between the cyclic and symmetric quartic rates.

\section{Cyclic covers and exceptional parameters}\label{sec:cyclic}

Throughout this section $P(Y)=1-(1-Y)^d$, $d,p\ge2$ and $c\in\mathbb C^\times$. Write $G_m=\operatorname{Gal}(M_m/\mathbb C(x))$. The local group is $C_d$ acting regularly. We distinguish the degree of one path from the order of the group acting on all paths.

\subsection{Characters and path norms}

For iterates of a single quadratic polynomial, Stoll's criterion \cite{Stoll1992} uses the square classes of the adjusted critical orbit. See \cite[Section~4.1, Theorem~4.5]{FPC} for the character argument and \cite{Stoll2026} for further work on quadratic iterates. For our correspondence the relevant quantities are products over paths. Write $F=\mathbb C(x)$, let $\mathcal P_j$ consist of all length-$j$ paths, and let $u_w$ denote the endpoint of $w$. Define
\begin{equation}\label{eq:norms}
N_j(x)=\prod_{w\in\mathcal P_j}(1-cu_w^p),\qquad N_0(x)=1-cx^p.
\end{equation}
The product in~\eqref{eq:norms} counts each endpoint once for every path leading to it. The products are nonzero polynomials by nonconstancy of the vertex functions, Galois invariance and integrality over $\mathbb C[x]$.

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:criterion}\textbf{Proposition~\thestatement{} (path-norm criterion).} Let $m\ge1$. For every prime $\ell\mid d$, fullness $G_m=W_m$ implies that $N_0,\ldots,N_{m-1}$ have linearly independent classes in $F^\times/(F^\times)^\ell$ over $\mathbb F_\ell$. If $d$ is a power of $\ell$, this independence is also sufficient.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} Write $\mu_k$ for the complex $k$th roots of unity. At a vertex $w$ of depth $j<m$ choose $r_w\in M_{j+1}\subseteq M_m$ with $r_w^d=1-cu_w^p$. Its children have labels $\zeta\in\mu_d$ and values $1-\zeta r_w$. For $\sigma\in\operatorname{Gal}(M_m/F)$ the local permutation from $w$ to $\sigma w$ is multiplication by $\sigma(r_w)/r_{\sigma w}\in\mu_d$. Thus the action embeds in $W_m$ without any separation hypothesis.

Fix a prime $\ell\mid d$. For $0\le j<m$ define $\chi_j$ on $W_m$ by multiplying the local rotations at depth $j$ and raising the result to $d/\ell$. The product is multiplicative since composition merely permutes the factors of one of the products. These characters form a basis of $\operatorname{Hom}(W_m,\mu_\ell)$ over $\mathbb F_\ell$. Indeed, on the bottom group $C_d^{d^{m-1}}$ any character of $W_m$ restricts to a character invariant under the transitive permutation of factors by $W_{m-1}$. The character group of a single factor with values in $\mu_\ell$ is generated by $\zeta\mapsto\zeta^{d/\ell}$. Thus the restriction is a power of the restriction of $\chi_{m-1}$. Dividing by that power gives a character factoring through $W_{m-1}$, and the assertion follows by induction from $W_0=1$.

Put $R_j=\prod_{w\in\mathcal P_j}r_w^{d/\ell}$. Then $R_j^\ell=N_j$ and $\sigma(R_j)/R_j=\chi_j(\sigma)$. Thus a nontrivial product $\prod_j\chi_j^{e_j}$ with $0\le e_j<\ell$ is trivial on $G_m$ exactly when $\prod_j R_j^{e_j}\in F$, equivalently when $\prod_jN_j^{e_j}\in(F^\times)^\ell$ since $\mu_\ell\subset F$. This proves necessity. If $d=\ell^a$, every proper subgroup of the finite $\ell$-group $W_m$ lies in a normal subgroup of index $\ell$, so such a character detects every proper image.\nobreak\hfill$\square$

\subsection{Fullness in arbitrary degree}

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:cyclic}\textbf{Theorem~\thestatement{} (all parameters).} For $P(Y)=1-(1-Y)^d$ and integers $p\ge d\ge2$, the geometric path group $G_m$ of $P(y)=cx^p$ is the full $m$-fold wreath power $W_m$ of $C_d$ for every $c\in\mathbb C^\times$ and $m\ge0$.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} For general $d$ we need independence across the first-level subtrees. We use the character calculation of Proposition~\ref{st:criterion}, without invoking its prime-power sufficiency statement.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{The norm operator.} For a nonzero polynomial $g$, take the product over the first step of a path. Writing $m_\beta$ for the multiplicity of a root $\beta$ of $g$, we have
\begin{equation}\label{eq:operator}
\begin{aligned}
\operatorname{Nm}(g)(x)&=\prod_{P(y)=cx^p}g(y)\\
&=A_g\prod_{\beta:g(\beta)=0}\bigl(cx^p-P(\beta)\bigr)^{m_\beta},
\qquad A_g\in\mathbb C^\times.
\end{aligned}
\end{equation}
Indeed, factoring $g$ reduces this identity to evaluating $P(Y)-cx^p$ at each $\beta$. The operator is multiplicative and $\operatorname{Nm}(N_j)=N_{j+1}$ by grouping paths by their first edge. Thus all $N_j$ belong to $\mathbb C[x^p]$.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Survival of a root.} Fix any prime $\ell$. For $g\in\mathbb C[x^p]\setminus\lbrace0\rbrace$ let $S_\ell(g)$ be the set of nonzero roots whose multiplicity is nonzero modulo $\ell$. Suppose $S_\ell(g)$ is nonempty. We claim there is a $q\notin\lbrace0,1\rbrace$ for which every solution of $cx^p=q$ lies in $S_\ell(\operatorname{Nm}(g))$.

Choose $\beta\in S_\ell(g)$ maximizing $|1-\beta|$. The entire $\mu_p$-orbit of $\beta$ lies in $S_\ell(g)$ with equal multiplicities. Since $|1-\zeta\beta|^2=1+|\beta|^2-2\operatorname{Re}(\zeta\beta)$, a maximizer has minimal real part on this orbit. Among $p$ equally spaced directions one lies within $\pi/p$ of the negative real axis. Thus $|\arg(-\beta)|\le\pi/p$ for the principal argument. In particular $\operatorname{Re}\beta\le0$, and $z=1-\beta$ satisfies
\begin{equation}\label{eq:angle}
|z|>1,\qquad |\arg z|<\pi/p.
\end{equation}
The strict angular inequality follows because adding $1$ to $-\beta$ strictly decreases the absolute argument when the imaginary part is nonzero, and otherwise the resulting argument is zero.

Set $q=P(\beta)=1-z^d$. By~\eqref{eq:angle}, $q$ is neither zero nor one. If $\beta'\in S_\ell(g)$ also maps to $q$, then $1-\beta'=\xi z$ for some $\xi\in\mu_d$. Consequently $\beta'$ is another maximizer and satisfies the same strict angle bound. The two arguments differ by less than $2\pi/p\le2\pi/d$, forcing $\xi=1$. This is where the inequality $p\ge d$ enters, including its boundary case.

For each solution $x_0$ of $cx^p=q$, the factor $cx^p-q$ has a simple zero at $x_0$. By~\eqref{eq:operator} the multiplicity there is $\sum_{\gamma:P(\gamma)=q}m_\gamma$, taking $m_\gamma=0$ for nonroots. The fiber omits zero because $P(0)=0$. Only $\beta$ contributes a nonzero residue modulo $\ell$, which proves the claim.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Independence.} We prove $S_\ell(f)\ne\varnothing$ for every product $f=\prod_{j=0}^kN_j^{e_j}$ with $0\le e_j<\ell$ and $e_k\ne0$. For $k=0$ this follows from the simple nonzero roots of $N_0$. For $k>0$ put $g=\prod_{i=0}^{k-1}N_i^{e_{i+1}}$. By induction $S_\ell(g)\ne\varnothing$. Now $f=N_0^{e_0}\operatorname{Nm}(g)$, and the claim supplies a root of $\operatorname{Nm}(g)$ of multiplicity nonzero modulo $\ell$ away from $cx^p=1$. The factor $N_0^{e_0}$ leaves that multiplicity unchanged. Thus $f$ cannot be an $\ell$th power in $F$.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Independence across subtrees.} Put $z^d=1-cx^p$ and $y_\zeta=1-\zeta z$ for $\zeta\in\mu_d$. Then $M_1=\mathbb C(x,z)$, and $\mathbb C(y_\zeta)=\mathbb C(z)=:K$ for each $\zeta$. We claim that the classes of all $N_k(y_\zeta)$, indexed by $(k,\zeta)$ with $k\ge0$, are independent modulo $\ell$th powers in $M_1$.

Take a finitely supported family of exponents $0\le e_{k,\zeta}<\ell$, not all zero, and put $g_\zeta=\prod_k N_k^{e_{k,\zeta}}$. By the preceding step some $S_\ell(g_\zeta)$ is nonempty. Choose a pair $(\zeta,\beta)$ maximizing $|1-\beta|$ over all $\beta\in S_\ell(g_\zeta)$ and all $\zeta$. For $z_0=\zeta^{-1}(1-\beta)$,~\eqref{eq:angle} gives $|z_0|>1$. At $z_0$ the order of $g_\zeta(1-\zeta z)$ is nonzero modulo $\ell$. If another factor indexed by $\zeta'$ had this property, then $\beta'=1-\zeta'z_0$ would be nonzero and would attain the same maximum in $S_\ell(g_{\zeta'})$. Both $1-\beta$ and $1-\beta'$ would satisfy~\eqref{eq:angle}, yet their ratio is $\zeta/\zeta'$. As before, $p\ge d$ forces $\zeta=\zeta'$.

The product therefore has order nonzero modulo $\ell$ at $z_0$. This order is unchanged at any place above $z_0$ in $M_1$, since $x^p=(1-z^d)/c$ is a unit there and its local roots are distinct. This proves the claim.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{A group observation.} A subgroup of a finite product of finite solvable groups which projects onto every factor is the whole product if no nontrivial character of the product with values in any $\mu_\ell$ for prime $\ell$ is trivial on the subgroup. Indeed, by induction the projection onto the product $A$ of all but the last factor is onto, since a character of $A$ extends trivially on the last factor $B$. For a subgroup $U$ projecting onto $A$ and $B$, the groups $U_A=\lbrace a:(a,1)\in U\rbrace$ and $U_B=\lbrace b:(1,b)\in U\rbrace$ are normal. Pairing coordinates in $U$ gives an isomorphism $A/U_A\simeq B/U_B$. If $U$ is proper, this common quotient is nontrivial and solvable, hence maps onto a cyclic group of prime order. The ratio of the two resulting characters is nontrivial on $A\times B$ and trivial on $U$, a contradiction.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Induction on depth.} The case $m=0$ is immediate. At depth one, $Z^d-(1-cx^p)$ is Eisenstein at a simple zero of $1-cx^p$, so $G_1=C_d$. Suppose $m\ge2$ and the result holds at depth $m-1$. For each $\zeta$, let $E_\zeta$ be the field over $K$ generated by the depth-$(m-1)$ subtree rooted at $y_\zeta$. By induction its group over $K$ is $W_{m-1}$. Also $M_1/K$ is cyclic since $x^p=(1-z^d)/c$ and $\mu_p\subset K$. The compositum of $M_1$ and all $E_\zeta$ is $M_m$. Restriction embeds $\operatorname{Gal}(M_m/K)$ into
\begin{equation}\label{eq:compositum}
\operatorname{Gal}(M_1/K)\times\prod_{\zeta\in\mu_d}\operatorname{Gal}(E_\zeta/K).
\end{equation}
The image projects onto each factor because each extension is Galois. All factors are solvable by the wreath recursion. If a nontrivial $\mu_\ell$-valued character of~\eqref{eq:compositum} were trivial on the image, it would have a nontrivial subtree component by surjectivity onto the first factor. Thus $\ell\mid d$. By the character calculation in Proposition~\ref{st:criterion} the product of its subtree components acts through the ratio $\sigma(R)/R$, where
\[
R^\ell=\prod_{\zeta,k}N_k(y_\zeta)^{e_{k,\zeta}},\qquad 0\le k\le m-2,
\]
with exponents reduced modulo $\ell$ and not all zero. On $\operatorname{Gal}(M_m/M_1)$ the first component is trivial, so $R$ would belong to $M_1$. This contradicts independence across subtrees. The group observation now gives equality in~\eqref{eq:compositum}. Taking the kernel of projection onto the first factor yields $|\operatorname{Gal}(M_m/M_1)|=|W_{m-1}|^d$. Hence $|G_m|=d|W_{m-1}|^d=|W_m|$ by decomposition at the root. The tree embedding proves equality.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:quadratic}\textbf{Corollary~\thestatement{} (quadratics and growth).} Every complex quadratic with a simple zero at zero has full geometric path groups at every depth for $p\ge2$ and $c\ne0$. For quadratics over $\mathbb A$ as above and for the integer polynomials of Theorem~\ref{st:cyclic} with $p\ge d$, take $c\in\mathbb A^\times$. Then the branch fixing zero has ordinary degree $d$ at each step, $\eta=\log d$ and $\delta=\log d/\log(d!)$. In particular $\delta=1$ in degree two.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} Write the quadratic as $P(Y)=AY+BY^2$, where $AB\ne0$. With $\rho=-A/(2B)$, setting $x=\rho u$ and $y=\rho v$ gives $2v-v^2=(2c\rho^{p-1}/A)u^p$. This invertible scaling identifies the path trees and preserves the nonzero parameter condition. Apply Theorem~\ref{st:cyclic} with $d=2$. For both families the degree and constant-field arguments leading to~\eqref{eq:degree} use only fullness and algebraic coefficients. Since $|H|=d$,~\eqref{eq:degree} gives the stated rates. Either sign of $c/P'(0)$ is allowed here: near zero the real branch satisfies $0<|T(x)|<|x|/2$ for small nonzero $x$, so small nonzero rational initial values give nonterminating algebraic orbits.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:overlap}\textbf{Example~\thestatement{} (overlapping branch sets).} For $d=p=2$, $P(Y)=2Y-Y^2$ and $c=1$, we have $B_0=\lbrace\pm1\rbrace$ and $B_1=\lbrace\pm1,\pm i\sqrt3\rbrace$. Indeed $N_1=(x^2-1)(x^2+3)$. Although $B_0\subset B_1$, the group is full at every depth by Corollary~\ref{st:quadratic}.

\subsection{Path degrees and a family of proper groups}

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:paths}\textbf{Proposition~\thestatement{} (single paths).} For all $d,p\ge2$ and $c\ne0$ in the cyclic family, every path of length $n$ has degree $d^n$ over $F$. In particular $G_n$ is transitive on these paths.

\Needspace{4\baselineskip}
\noindent \textbf{Proof.} Let $\mathcal O_n$ be the coordinate ring over $\mathbb C$ in $u_0,\ldots,u_n$ with relations $P(u_{j+1})=cu_j^p$ for $0\le j<n$. The leading coefficient of $P$ is $(-1)^{d+1}$, so each successive equation can be made monic in its new variable by a sign change. Hence $\mathcal O_n$ is free of rank $d^n$ over $\mathbb C[u_0]$. We prove by induction that it is a domain, starting with $\mathcal O_0=\mathbb C[u_0]$.

Assume $\mathcal O_n$ is a domain. Choose $b_n$ with $cb_n^p=1$ and $\operatorname{Re}b_n\le0$. Recursively choose $b_j$ with $cb_j^p=P(b_{j+1})$ and $\operatorname{Re}b_j\le0$. These choices exist because the $p$ roots sum to zero. They are all nonzero: for $b\ne0$ with $\operatorname{Re}b\le0$ one has $|1-b|>1$, hence $P(b)\ne0$.

At the resulting point the Jacobian of the relations with respect to $u_0,\ldots,u_{n-1}$ is triangular with diagonal entries $-cpb_j^{p-1}\ne0$. The curve is smooth there with local parameter $u_n-b_n$. Thus $1-cu_n^p$ has valuation one. The next equation $Z^d=1-cu_n^p$, with $Z=1-u_{n+1}$, is Eisenstein for this valuation. It is irreducible over $\operatorname{Frac}(\mathcal O_n)$ and monicity embeds $\mathcal O_{n+1}$ into the resulting field. This completes the induction. Localizing over $\mathbb C(u_0)$ gives a field of degree $d^n$, whose embeddings correspond to all paths.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:collision}\textbf{Proposition~\thestatement{} (a collision at order two).} For $P(Y)=1-(1-Y)^d$, let $p=2$, let $d\ge4$ be even, and put $c=-\cot^2(\pi/d)$. Then the geometric path group $G_m$ of $P(y)=cx^2$ is a proper subgroup of the $m$-fold wreath power $W_m$ of $C_d$ for every $m\ge2$. More precisely, for $n\ge1$,
\begin{equation}\label{eq:kernel}
|\ker(G_{n+1}\longrightarrow G_n)|\le d^{\,d^n-d^{n-1}},
\end{equation}
with equality for $n=1$. The real branch fixing zero has ordinary degree $d$ at every step and satisfies
\begin{equation}\label{eq:upper}
\eta\le(1-1/d)\log d,\qquad
\delta\le\frac{(1-1/d)\log d}{\log(d!)}.
\end{equation}
\Needspace{4\baselineskip}
\noindent \textbf{Proof.} Write $\theta=\pi/d$. The roots $\pm i\tan\theta$ of $N_0$ have the same image $q=1+\sec^d\theta$ under $P$, since $1\pm i\tan\theta=\sec\theta\,e^{\pm i\theta}$. Thus $N_1$ is a nonzero constant times $(cx^2-q)^2$ by~\eqref{eq:operator}. The level-one character with $\ell=2$ in Proposition~\ref{st:criterion} is trivial on the image. Properness persists by restriction.

For the kernel estimate, fix a vertex $u$ at depth $n-1$. Write its children as $y_k=1-\xi^k z$, where $\xi=e^{2\pi i/d}$, $z^d=1-cu^2$ and indices are taken modulo $d$. As polynomials in $z$, the factors $h_k=1-cy_k^2$ have simple roots $t_k,t_{k+1}$, where $t_k=\sec\theta\,e^{i(1-2k)\theta}$. Each root is shared by adjacent factors, so $\prod_k h_k^{(-1)^k}$ is constant because $d$ is even. Choosing $r_k^d=h_k$ gives $\prod_k r_k^{(-1)^k}\in\mathbb C^\times$. Hence the rotations $\lambda_k$ of these radicals under a kernel element satisfy $\prod_k\lambda_k^{(-1)^k}=1$. This leaves at most $d^{d-1}$ choices per sibling group. The $d^{n-1}$ groups have disjoint sets of labels, proving~\eqref{eq:kernel}.

At $n=1$, every $t_k$ has modulus greater than one, so $M_1/\mathbb C(z)$ is unramified there. At a place over $t_k$ the valuation of $\prod_j h_j^{a_j}$ is $a_{k-1}+a_k$. A $d$th power in $M_1$ therefore requires $a_k\equiv-a_{k-1}\pmod d$ for all $k$. The alternating relation accounts for all these vectors. The classes of the $h_j$ generate a subgroup of order $d^{d-1}$ modulo $d$th powers, so Kummer theory gives $[M_2:M_1]=d^{d-1}$.

Finally $c$ is real algebraic since $e^{i\theta}$ is a root of unity. Proposition~\ref{st:paths} implies that each arithmetic path also has degree $d^n$ and its geometric normal closure is $M_n$. The constant-field argument of Section~\ref{sec:kernels} gives $[L_n:K_0]=e_n|G_n|$ with $e_n\in\lbrace1,2\rbrace$. Taking ratios and applying~\eqref{eq:kernel} yields~\eqref{eq:upper}. The branch has leading term $(c/d)x^2$ and small nonzero rational initial values give nonterminating algebraic orbits.\nobreak\hfill$\square$

\subsection{Exact growth for degrees that are powers of two}

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:exact}\textbf{Theorem~\thestatement{}.} Let $d=2^a$ with $a\ge2$, $P(Y)=1-(1-Y)^d$, $p=2$ and $c=-\cot^2(\pi/d)$. For $P(y)=cx^2$ write $\mathcal K_n=\ker(G_{n+1}\to G_n)$. The alternating sibling relations in Proposition~\ref{st:collision} generate all relations modulo $d$th powers at every step. For $n\ge1$,
\begin{equation}\label{eq:orders}
|\mathcal K_n|=d^{\,d^n-d^{n-1}},\qquad |G_n|=d^{\,d^{n-1}}.
\end{equation}
The real branch $T(x)=1-(1-cx^2)^{1/d}$ has order two and ordinary degree $d$ at each step. Over $\mathbb A(x)$ one has $a_0=2d$ and $a_n=|\mathcal K_n|$ for $n\ge1$. In particular,
\begin{equation}\label{eq:exact}
\eta=(1-1/d)\log d,\qquad
\delta=\frac{(1-1/d)\log d}{\log(d!)},\qquad
\lim_{n\to\infty}d^{-n}v_2(a_n)=a(1-1/d).
\end{equation}
\Needspace{4\baselineskip}
\noindent \textbf{Proof.} The alternating relations of Proposition~\ref{st:collision} give the upper bound in~\eqref{eq:orders}. To rule out additional relations, we first construct independent square classes over $F=\mathbb C(x)$ and then show inductively that each new class remains nonsquare at the required level.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{An odd prime for the collision value.} Put $\theta=\pi/d$, $\xi=e^{2\pi i/d}$, $s=\sec^2\theta$ and $q=1+s^{d/2}$. We need an additive valuation $\nu$ of odd residue characteristic on $\overline{\mathbb Q}$ with $\nu(q)>0$ and $\nu(c)=0$. No condition on the exact multiplicity of a prime divisor of $q$ will be needed.

Work in $\mathbb Q(\xi)$. The primitive $d$th roots are the odd powers of $\xi$, so evaluating $Z^{d/2}+1$ at $-1$ gives $\prod_{k\ \mathrm{odd},\,1\le k<d}(1+\xi^k)=2$. Consequently
\[
s=\frac{4\xi}{(1+\xi)^2}
=\xi\left(\prod_{\substack{1<k<d\\ k\ \mathrm{odd}}}(1+\xi^k)\right)^2
\qquad\text{and}\qquad c=-\frac1{s-1}.
\]
Thus $s$ is integral. At every prime over $2$ the reduction of $\xi$ is $1$, since its order divides a power of two. The product on the right has at least one factor, so $s$ reduces to zero and $q$ to one. On the other hand, every conjugate of $q$ is $1+\sec^d(k\pi/d)>1$ for some odd $k$. Its absolute norm is therefore an integer greater than one. Choose a prime ideal dividing $(q)$ in the ring of integers of $\mathbb Q(\xi)$ and denote by $\nu$ an extension of its valuation to $\overline{\mathbb Q}$. This prime is odd, and $s$ cannot reduce to $1$ there, since then $q$ would reduce to $2$. Thus $\nu(q)>0$ and $\nu(s-1)=0$, so $\nu(c)=0$.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Independent square classes.} Define $Q_0(x)=q-cx^2$ and $Q_{j+1}=\operatorname{Nm}(Q_j)$ using~\eqref{eq:operator}. We claim that $Q_j$ has $2^{j+1}$ simple roots, all of valuation
\[
\nu(\beta)=\frac{\nu(q)}{2^{j+1}}\qquad(Q_j(\beta)=0).
\]
This holds for $Q_0$. On the set of algebraic numbers of positive valuation, $P$ preserves valuations and is injective. Indeed, $\nu(d)=0$ because $d$ is a power of two and the residue characteristic is odd. In $P(Y)=dY+Y^2 H_0(Y)$ with $H_0\in\mathbb Z[Y]$, the linear term therefore has strictly smaller valuation than all higher terms at every nonzero argument of positive valuation. For distinct $\beta,\gamma$ of positive valuation, the difference quotient $(P(\beta)-P(\gamma))/(\beta-\gamma)$ reduces to $d$. Hence the nonzero roots $\beta$ of $Q_j$ have distinct nonzero images $P(\beta)$ of the same valuation. Formula~\eqref{eq:operator} replaces each by the two simple roots of $cx^2=P(\beta)$, halving the valuation. This proves the claim.

It follows that the root sets of the $Q_j$ are pairwise disjoint and avoid the roots of $N_0=1-cx^2$, which have valuation zero. The latter roots are simple as well. Orders at these distinct complex roots now show that $N_0,Q_0,Q_1,\ldots$ have independent square classes in $F=\mathbb C(x)$. The arithmetic valuation was used only to separate algebraic roots before taking these orders.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Relations and fixed classes.} For $w\in\mathcal P_n$ put $h_w=1-cu_w^2$ and choose $r_w\in M_{n+1}$ with $r_w^d=h_w$. Write $\Lambda_n=(\mathbb Z/d\mathbb Z)^{\mathcal P_n}$ and define
\[
\mathcal R_n=\left\lbrace \lambda\in\Lambda_n:
\prod_{w\in\mathcal P_n}h_w^{\lambda_w}\in(M_n^\times)^d\right\rbrace.
\]
For $n\ge1$, let $\mathcal S_n$ be generated by one alternating vector $((-1)^k)_{0\le k<d}$ on each sibling group, with children ordered as $1-\xi^k r_v$ at a parent $v$. Proposition~\ref{st:collision} gives $\mathcal S_n\subseteq\mathcal R_n$ and disjoint supports give $|\mathcal S_n|=d^{d^{n-1}}$. Both subgroups are $G_n$-stable, since local rotations preserve each alternating pattern up to sign. The Kummer pairing gives
\begin{equation}\label{eq:pairing}
\Lambda_n/\mathcal R_n\simeq\operatorname{Hom}(\mathcal K_n,\mu_d),\qquad
\lambda\longmapsto\left(\sigma\mapsto\prod_w(\sigma(r_w)/r_w)^{\lambda_w}\right).
\end{equation}
This is $G_n$-equivariant for permutation of paths and conjugation on the kernel. Indeed, changing a radical by a $d$th root of unity leaves each ratio unchanged, and the kernel is abelian, so the choice of lift for conjugation is immaterial.

In $\Lambda_n/\mathcal S_n$ there is exactly one $G_n$-fixed class of order two. To see this, decompose the quotient into sibling blocks
\[
\Lambda_{\mathrm{sib}}=(\mathbb Z/d\mathbb Z)^d/\langle ((-1)^k)_{0\le k<d}\rangle.
\]
Proposition~\ref{st:paths} gives transitivity on parents and on the next level. The stabilizer of a parent therefore acts transitively on its children, hence as the full $C_d$. A fixed tuple is determined by its value on one block, which must be invariant under cyclic shift. A representative $\lambda$ satisfies $\lambda_{k-1}-\lambda_k=b(-1)^k$ modulo $d$ for some $b$. Its entries alternate between $t$ and $t+b$. Subtracting $t$ times the alternating vector leaves entries $0,2t+b,0,2t+b,\ldots$. These representatives are unique since any nonzero multiple of the alternating vector has nonzero first entry. Thus the fixed subgroup of a block is cyclic of order $d$, with unique order-two class represented by $(0,d/2,0,d/2,\ldots)$. Putting this pattern on every block defines a vector $\tau_n$ whose class is invariant under rotations and permutations of blocks. This is the asserted unique class. For $d=4$ it is also the class of the all-ones vector, which has order $d/2$ in general.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{The square root detected by the fixed class.} Let $O_j$ be the vertices at depth $j\ge1$ with odd child index in their respective sibling groups. For one parent with coordinate $u$, write $y_k=1-\xi^k z$ with $z^d=1-cu^2$. As in Proposition~\ref{st:collision}, the zeros in $z$ of $1-cy_k^2$ are $t_k$ and $t_{k+1}$, where $t_k=\sec\theta\,e^{i(1-2k)\theta}$. For odd $k$ these pairs partition the $d$ distinct roots of $z^d+\sec^d\theta$. Hence
\[
\prod_{\substack{0\le k<d\\ k\ \mathrm{odd}}}(1-cy_k^2)=C(z^d+\sec^d\theta)=C(q-cu^2),\qquad C=(-c)^{d/2}.
\]
The same constant applies to every parent. Indeed, the leading coefficient in $z$ is $(-c)^{d/2}\xi^{2(1+3+\cdots+(d-1))}=(-c)^{d/2}$, since the exponent of $\xi$ is $d^2/2$. Multiplying over the $d^{j-1}$ parents gives, for $U_j=\prod_{w\in O_j}r_w^{d/2}$,
\begin{equation}\label{eq:odd}
U_j^2=\prod_{w\in O_j}h_w=C^{d^{j-1}}Q_{j-1}(x).
\end{equation}
Indeed the product of $Q_0$ over depth-$(j-1)$ paths is its $(j-1)$-fold norm. Thus $U_j\in M_{j+1}$ differs from $\sqrt{Q_{j-1}}$ by a nonzero complex constant. Its quadratic character restricts to the image of $\tau_j$ under~\eqref{eq:pairing}.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Induction on the relations.} We prove $\mathcal R_n=\mathcal S_n$ for all $n\ge1$. Assume this for $1\le j<n$. The cyclic group $G_1$ of order $d$ has one nontrivial quadratic character, given by $\sqrt{N_0}$. For each $1\le j<n$ the restriction of a quadratic character of $G_{j+1}$ to $\mathcal K_j$ is $G_j$-invariant. By~\eqref{eq:pairing}, the induction hypothesis and the fixed-class calculation, this restriction is trivial or corresponds to $\tau_j$. In the latter case dividing by the character of $U_j$ gives a character factoring through $G_j$. Thus every quadratic character of $G_n$ is a product of those attached to $N_0,Q_0,\ldots,Q_{n-2}$, with only $N_0$ for $n=1$.

If $\mathcal R_n/\mathcal S_n$ were nonzero, its subgroup killed by two would have even order. Since $G_n\le W_n$ is a $2$-group, every orbit of size greater than one has even size. Besides zero there must be another fixed point, necessarily the class of $\tau_n$. Thus $\tau_n\in\mathcal R_n$. By~\eqref{eq:pairing} the kernel $\mathcal K_n$ would fix $U_n$, so~\eqref{eq:odd} would put $\sqrt{Q_{n-1}}$ in $M_n$. Its character would then be a product of the earlier characters. Dividing by the corresponding product of earlier square roots gives an element of $F$, contradicting square-class independence. This closes the induction.

\Needspace{4\baselineskip}\smallskip
\noindent \emph{Degrees and rates.} Formula~\eqref{eq:pairing} gives $|\mathcal K_n|=|\Lambda_n|/|\mathcal S_n|$, proving the first equality of~\eqref{eq:orders}. Multiplication from $|G_1|=d$ gives the second. The expansion $T(x)=(c/d)x^2+O(x^4)$ gives order two, and Proposition~\ref{st:paths} gives ordinary degree $d$. The splitting field $L_1$ contains $\mu_d$ by taking ratios of roots of $Z^d=1-cx^2$. In particular $i\in L_1$ since $4\mid d$. Thus $e_0=1$ and $e_n=2$ for all $n\ge1$ in the comparison $[L_n:K_0]=e_n|G_n|$ of Proposition~\ref{st:collision}. Successive ratios give the asserted $a_n$ and~\eqref{eq:exact}.\nobreak\hfill$\square$

\Needspace{6\baselineskip}\medskip
\noindent\refstepcounter{statement}\label{st:quartic}\textbf{Example~\thestatement{} (degree four).} For $d=4$ we have $c=-1$, $q=5$ and $T(x)=1-(1+x^2)^{1/4}$. Theorem~\ref{st:exact} gives $a_0=8$, $|G_n|=4^{4^{n-1}}$ for $n\ge1$, and
\[
\eta=\tfrac32\log2,\qquad \delta=\frac{3\log2}{2\log24},\qquad
\lim_{n\to\infty}4^{-n}v_2(a_n)=\tfrac32.
\]
This normalized rate is positive and strictly below $\log4/\log24$ for the same $P$ at large positive $c$. The branches for $c=-1$ and for sufficiently large positive real algebraic $c$ are both realized in one real coordinate using two successive nonnegative square roots.

\section{Scope and open questions}

At fixed $d$ the full-wreath construction of Theorem~\ref{st:main} gives only finitely many rates since $S_d$ has finitely many subgroups. Theorem~\ref{st:exact} shows why the one-step monodromy group alone cannot determine the rate outside that construction. The arithmetic examples of Theorem~\ref{st:main} use monodromy groups of polynomials over $\mathbb A$ satisfying Theorem~\ref{st:main}(ii). There is a necessary reality condition. Choose a real base point $z_0>\max_{v\in V}|v|$. Complex conjugation permutes its fiber and carries each loop to its reflected loop, so the induced permutation normalizes $H$. Reflection reverses the large circle centered at zero through the base point. Hence this normalizer element conjugates the inertia $d$-cycle at infinity to its inverse.

This condition excludes the degree-seven action of $H=\operatorname{GL}_3(2)=\operatorname{PGL}_3(2)=\operatorname{PSL}_3(2)$, which occurs over $\mathbb C$ \cite[Section~2.2, Theorem (ii)]{Muller}. Translations put a regular fiber over zero and one of its points at the origin. On triples of nonzero vectors the two orbits are the seven lines $\lbrace u,v,u+v\rbrace$ and the 28 unordered bases. A normalizing permutation preserves lines, hence is additive after fixing zero and belongs to $H$. An element of order seven is diagonalizable over $\overline{\mathbb F}_2$ by separability of $X^7-1$. Its spectrum consists of a primitive seventh root $\lambda$ and its conjugates $\lambda^2,\lambda^4$, disjoint from the inverse spectrum. Thus no normalizer element inverts it.

For a single quadratic morphism $f$ over $\mathbb C$ with infinite postcritical set and critical points $p_0,q_0$, Pink \cite[Theorems~4.8.1 and 4.4.2]{PinkMorphisms} obtains the full geometric tree group unless $f^{r+1}(p_0)=f^{r+1}(q_0)$ for some $r\ge1$. For the least such $r$ the Hausdorff dimension is $1-2^{-r}$. The equality is at the same iterate of both points. For polynomials over $\mathbb C$ of arbitrary degree with all finite critical points wandering, Zhu \cite{Zhu} proves that the geometric iterated Galois group is of finite type.

Theorem~\ref{st:cyclic} gives fullness for the entire cyclic family when $p\ge d$, while Proposition~\ref{st:collision} supplies exceptions for $p=2$ and even $d\ge4$. Which triples $(d,p,c)$ with $2\le p<d$ give full groups at every depth? Theorem~\ref{st:exact} settles equality in~\eqref{eq:kernel} at every depth when $d$ is a power of two. For even $d$ with an odd prime factor, do the alternating sibling relations in Proposition~\ref{st:collision} account for all relations at every depth? The fixed-point argument on the relation module uses the fact that the acting group is a $2$-group.

By Corollary~\ref{st:quadratic} no quadratic correspondence of the form~\eqref{eq:branch} in our class gives an intermediate binary rate. For superattracting real analytic germs of prescribed order $p\ge2$ and ordinary degree two, which rates $0<\delta<1$ occur beyond the order-two example $\delta=1/2$ of \cite[Section~7]{KatoRadicals}? Can the unnormalized degrees $a_n$ of a general analytic germ as in~\eqref{eq:growth} remain bounded without becoming eventually constant?

For comparison, Bridy, Doyle, Ghioca, Hsia and Tucker \cite{BridyEtAl} study finite index in iterated cyclic wreath products for preimage trees of a single unicritical polynomial of prime-power degree over a function field. Here the relations in Proposition~\ref{st:collision} recur at each vertex and force unbounded index.

\Needspace{18\baselineskip}
\section*{AI disclosure}
\begingroup\small

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used from the initial research through proof development and verification, literature checks, drafting, revision, and preparation and verification of the \LaTeX{} source and PDF. Its contributions include the two separation arguments, the kernel calculation, the level-character proof and prime-power extension, the degree-seven obstruction, the single-path degree proof and the exact depth-two index calculation. It verified the quartic and power-of-two arguments, replaced the valuation-one hypothesis by a proof using an odd prime and separation of roots, and determined the arithmetic step degrees in Theorem~\ref{st:exact}. It also reformatted references [1] and [9] for Hexagon.

Claude Opus 5.6 provided AI review of successive drafts, literature comparisons and suggestions on the real-coefficient restriction, exceptional parameters, the dihedral example and the binary criterion. It proposed the all-depth results for prime degrees and then arbitrary $d\le p$, with proofs using angular separation, subtree independence and solvable groups. It also supplied the even-degree counterexamples and the alternating relation underlying~\eqref{eq:kernel}. ChatGPT checked and adapted these arguments, combining the first extension and the subtree fields in~\eqref{eq:compositum}. Claude Opus 5.6 proposed the exact quartic growth formula and its proof using Eisenstein polynomials at $5$, fixed classes of relations and quadratic characters. It also proposed the extension to powers of two under a valuation-one hypothesis and identified the odd-index product representing the fixed class.

\par\endgroup
\end{document}